\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,hyperref,geometry}
\hypersetup{pdftitle={A logarithmic remainder for the ordinary n-queens count},pdfauthor={Gabriel Arellano},colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\title{A logarithmic remainder for the ordinary $n$-queens count}
\author{Gabriel Arellano}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Let $Q_n$ count placements of $n$ mutually nonattacking queens on the ordinary $n\times n$ board, with distinct symmetric images counted separately. Simkin proved that $Q_n^{1/n}/n\to e^{-\alpha}$. We prove that $\log Q_n=n(\log n-\alpha)+\Theta(\log n)$, with positive remainder. For all sufficiently large $n$ the remainder lies between $\frac12\log n$ and $K\log n$ for an explicit absolute constant $K$. The lower bound retains a further positive constant up to an arbitrarily small loss. The proof combines a comparison across board sizes, a deletion estimate and an encoding whose weights depend on previously revealed queens. A thermodynamic calculation by Liu, Liao and Wang anticipated the $O(\log n)$ bound on the absolute remainder. The signed bounds and the identification of the rate have been formalized in Lean.
\end{abstract}

\section{The size and sign of the correction}
How large is the factor that disappears on taking $n$th roots? Write $Q_n$ for the number of permutations $\sigma$ of $\{0,\ldots,n-1\}$ such that
\[
  \abs{\sigma(i)-\sigma(j)}\ne\abs{i-j}\qquad(i\ne j).
\]
Equivalently, $i+\sigma(i)$ and $i-\sigma(i)$ are separately injective over the integers. Every row and column has one queen. Diagonals do not wrap around, and different images under board symmetries count separately. For example, $Q_4=2$.

All logarithms are natural. Simkin's Theorem 1.1 \cite{simkin} gives a unique real $\alpha$ with $Q_n^{1/n}/n\to e^{-\alpha}$. Taking logarithms gives
\[
 \log Q_n=n(\log n-\alpha)+o(n).
\]
Our result is
\begin{equation}\label{eq:box}
 \boxed{\displaystyle\log Q_n=n(\log n-\alpha)+\Theta(\log n).}
\end{equation}
Here $\Theta$ bounds the remainder itself above and below by \emph{positive} multiples of $\log n$. In particular, the ratio to $(ne^{-\alpha})^n$ tends to infinity and is at most polynomial.

\begin{theorem}[Logarithmic remainder]\label{thm:main}
Put $R_n=\log Q_n-n(\log n-\alpha)$ when $Q_n>0$, and $K=312+2e^{532}+e^{456}$. For all sufficiently large integers $n$, $Q_n>0$ and
\begin{equation}\label{eq:log}
 \tfrac12\log n\le R_n\le K\log n .
\end{equation}
For every $\varepsilon>0$ there is $N_\varepsilon$ such that for every $n\ge N_\varepsilon$,
\begin{equation}\label{eq:strong}
 \sqrt{4\pi n}\,e^{-3/10-\varepsilon}
 \le \frac{Q_n}{(ne^{-\alpha})^n}\le n^K .
\end{equation}
\end{theorem}

For sufficiently small $\varepsilon$, the lower bound in \eqref{eq:strong} improves the one in \eqref{eq:log}. The extra constant on the logarithmic scale is $\frac12\log(4\pi)-3/10$, up to $\varepsilon$. We give no numerical threshold and make no assertion with $\varepsilon=0$.

\begin{corollary}\label{cor:power}
For every sufficiently large $n$ there exists $\beta_n\in[1/2,K]$ with $Q_n=(ne^{-\alpha})^n n^{\beta_n}$. Furthermore,
\[
 \liminf_{n\to\infty}\frac{Q_n}{n!e^{(1-\alpha)n}}\ge\sqrt{2}\,e^{-3/10}>1 .
\]
\end{corollary}
\begin{proof}
Take $\beta_n=R_n/\log n$. For the second assertion use Stirling's formula in \eqref{eq:strong} and let $\varepsilon$ decrease to zero after taking the lower limit.
\end{proof}
The exponent may vary with $n$. Green's problem 97 \cite{green} asks for an asymptotic for the count itself. We obtain no relative equivalent.

\paragraph{The rate.}
For orientation, the companion computation \cite{alpha}, following earlier numerical bounds \cite{nobel}, reports
$\alpha=1.944001022600001490779079686406\ldots$
with 129 significant digits in its data file. This is a computer-assisted enclosure with three estimates still open in Lean. No decimal approximation enters the proof. Replacing $\alpha$ by $\alpha+\Delta$ adds $n\Delta$ to $R_n$, which for fixed nonzero $\Delta$ eventually dominates $\log n$ in magnitude.

\paragraph{Where the accuracy comes from.}
We first compare a fitted finite board with every fixed profile. Doubling a board amplifies any excessive deficit, so even a comparison with an error depending on the profile suffices. This leaves an error $O(1/n)$ in the extensive objective. A deletion estimate then preserves a constant gain over the factorial scale. The upper bound is more sensitive to the last few queens. We charge for revealing queens at independent discrete times, updating the charge on one diagonal from the past history on the other diagonals. The terms of order $n$ cancel against the same fitted objective. A harmonic sum remains.

\section{Finite-board inputs and the rate}
\subsection{Profiles and the exact normalization}
For a board of order $m>0$ let $q_e>0$, with row and column sums one. Write $s(e)=i+j$ and $d(e)=i-j+m-1$ for the two diagonal labels of a cell $e=(i,j)$. Each orientation is a separate family, with indices $0,\dots,2m-1$. The last label in each family is empty. Define
\[
  p_v=\sum_{e\in v}q_e,\qquad h_v=1-p_v .
\]
We call the profile strictly feasible and symmetric if $h_v>0$ and $q_{i,j}=q_{i,m-1-j}$. Thus the two oriented load lists coincide, and an empty label contributes $1\log1=0$. Define
\begin{equation}\label{eq:G}
 G_m(q)=\sum_e q_e\log(mq_e)+\sum_v h_v\log h_v,
 \qquad A_m(q)=3+G_m(q)/m .
\end{equation}
The second sum is over both orientations. Let $\mathcal C$ be the set of costs $A_m(q)$ over all strictly feasible symmetric finite profiles of all positive orders. Set $\alpha_*=\inf\mathcal C$. We verify that this is a finite real number and that it is the rate in the theorem.

We state the finite-board results we use with their hypotheses. The companion Lean sources \cite{snapshot} contain their proofs, including the construction of the fit, deletion and the determinant estimate. We give the comparison argument and the full coding argument below.

\paragraph{Choice of fit.}
Use one real coordinate $\lambda_v$ per row, column and nonempty diagonal, with $L(e)$ the four labels at $e$. Minimize
\[
 J_n(\lambda)=\sum_e n^{-1}\exp\Big(\sum_{v\in L(e)}\lambda_v\Big)
       +\sum_{v\ {\rm diagonal}} e^{\lambda_v}-\sum_v\lambda_v
\]
over real coordinates, normalizing the row and column coordinate sums to be equal. The minimum over all coordinates is the same, since adding a constant on rows and its negative on columns preserves $J_n$. At a minimizer let $q_e$ be the corresponding term of the cell sum. Stationarity gives unit row and column masses and $e^{\lambda_v}=h_v$ on diagonals. The second directional derivative is a sum of squares with positive weights. Its null space requires zero diagonal increments and opposite constant axial increments, so this normalization gives uniqueness. Reflection therefore preserves the fit. Throughout, a fitted board means the normalized minimizer supplied by the next lemma.

\begin{lemma}[Fitted boards]\label{lem:fit}
For each $n\ge1224$ there is a normalized minimizer giving a strictly feasible symmetric profile $q$ with positive row factors $x_i$, column factors $y_j$ and
\begin{equation}\label{eq:fit}
 nq_{ij}=x_i y_j h_{s(i,j)}h_{d(i,j)},\quad
 nq_{ij}\le a=e^{304},\quad h_v\ge c=e^{-76}.
\end{equation}
Here $x_i,y_j$ are the exponential row and column factors, and $|\lambda_v|\le76$ on every label. The reduced objective is
\[
 b_n=J_n(\lambda)-(4n-2)-n=-2n-G_n(q).
\] For every complete placement $U$,
\begin{equation}\label{eq:cost}
 C_U+\sum_{v\text{ unused by }U}\log h_v
 =G_n(q)-n\log n=-b_n-2n-n\log n,\qquad
 C_U=\sum_{e\in U}\log q_e .
\end{equation}
\end{lemma}
\noindent
The existence and uniform bounds come from the full-board reference and fitting result in R3.H2 \cite{h2}. Reflection and the normalization are in \code{Price.lean}. In the formal development, one works with real logarithmic label coordinates. The construction starts from a positive bounded trial matrix at every order $n\ge1224$. To see the cost identity in \eqref{eq:cost}, expand $\log(nq_e)$ using \eqref{eq:fit}. Row and column sums are one and $p_v+h_v=1$, so $G_n(q)$ is the sum of all row, column and diagonal log factors. In $C_U$, every axial factor occurs once and each used diagonal factor occurs once. Adding the unused ones completes the same sum and subtracts $n\log n$.

\begin{lemma}[Comparison and doubling]\label{lem:comp}
Let $b_n$ be the reduced objective of any fitted board of order $n\ge1224$. For each fixed $w\in\mathcal C$, realized by a profile of order $m$, and $n=tm+r$ with $t\ge1$, $0\le r<m$,
\begin{equation}\label{eq:profile}
 b_n\ge -2n-tm(w-3)-152r
       =n(1-w)-(155-w)r .
\end{equation}
For $n\ge1224$ and any fitted boards at $n$ and $2n$,
\begin{equation}\label{eq:double}
 b_{2n}-2b_n\le K_0/n,\qquad K_0=e^{760}.
\end{equation}
\end{lemma}
\noindent
The first input is R3.H2's comparison of a fixed finite profile with a larger board, retaining the incomplete block error. The second uses the doubled trial of A000170 \cite{cloitre}, with the bound $a^2/c^2$. Both inequalities are for the reduced objective, not for $\log Q_n$ directly. See \code{Simkin.comparison} (\code{Profile.lean}) and \code{Border.doubled} (\code{Lower.lean}). We do not import a conjectured inequality about the counts.

\begin{proposition}[Quantitative bridge]\label{prop:bridge}
For every fitted board of order $n\ge1224$,
\begin{equation}\label{eq:bridge}
 n(1-\alpha_*)-K_0/n\le b_n\le n(1-\alpha_*).
\end{equation}
\end{proposition}
\begin{proof}
Fix $w\in\mathcal C$ and its realizing order $m$. Define $D_n=n(1-w)-b_n-K_0/n$. By \eqref{eq:profile}, $D_n$ is bounded above independently of $n$ for $n\ge m$. For a fixed starting order, all sufficiently late doublings lie in this range. By \eqref{eq:double},
\[
 D_{2n}-2D_n=-(b_{2n}-2b_n)+\frac{3K_0}{2n}
 \ge\frac{K_0}{2n}>0.
\]
Start at any $n\ge1224$. The fit exists at each successive doubled order. If $D_n>0$ at the starting order, then the defect grows at least as $2^jD_n$ at order $2^jn$, a contradiction. Hence $b_n\ge n(1-w)-K_0/n$ for every $w\in\mathcal C$.

To see that $\mathcal C$ is nonempty, observe that the order-four matrix taking value $1/8$ when row and column are both boundary indices or both interior indices, and $3/8$ otherwise, is strictly feasible. The inequality just proved at $n=1224$ gives a finite lower bound on $w$. Thus $\alpha_*$ is a finite real, and taking the infimum (after the argument for each fixed profile) proves the left inequality in \eqref{eq:bridge}. No uniformity of the incomplete-block bound in $m$ is required. Since the fitted board itself contributes $A_n(q)$ to $\mathcal C$, we have $\alpha_*\le3+G_n(q)/n=1-b_n/n$, proving the right inequality.
\end{proof}

\section{The lower bound}
Here we use the fitted-board lower counting estimate proved by the deletion development of R3.H2. To specify its determinant precisely, use the $6n-2$ labels of the actual board (all rows, columns, and the $2n-1$ nonempty diagonal labels in each orientation).  Define a vector $g$ that is $1$ on row labels, $-1$ on column labels and zero on diagonals. The gauge-corrected matrix is
\[
 M_{vw}=\mathbf1_{v=w}
   +\sum_{\substack{e:\ v,w\in L(e)\\v\ne w}}q_e
   +\frac{g_vg_w}{2n},\qquad \Gamma=\det M .
\]
This is the matrix \code{fullM} in \code{Base.lean} (the formula follows from \code{shiftedMat\_entry} in \code{Foundation.lean}). Only the actual labels enter this determinant.

\begin{lemma}[Uniform deletion estimate and determinant gain]\label{lem:low}
For each $\eta>0$, eventually in $n$, every fitted board with the above uniform factor bounds satisfies $Q_n>0$ and
\begin{equation}\label{eq:gain}
 \log(Q_n/n!)\ge b_n+g_n-\eta,
 \qquad g_n=\tfrac12(\log2-\log\Gamma)-\tfrac32\sum_e q_e^2 .
\end{equation}
For a fitted board of order $n\ge1224$, the matrix $M$ is positive definite and
\begin{equation}\label{eq:det}
 \log\Gamma\le3/5-3\sum_e q_e^2 .
\end{equation}
\end{lemma}
\noindent
The deletion proof starts from the frame consisting of all cells with masses $q_e$, diagonal slacks $h_v$ and log coordinates $\lambda_v$ reduced by $\frac12\log n$ on rows and columns. This changes the sum of the coordinates by $-n\log n$, making the leading term of the frame estimate $\log(n!)-2n-G_n(q)$. The proof covers all sufficiently large consecutive orders by intervals $j^{12}\le n<(j+1)^{12}$. The quantifier over full frames follows the eventual quantifier over $n$. Thus the lower estimate is uniform over the chosen fitted boards. In the formalization the relevant inputs are \code{Cloitre.fittedAll}, \code{full\_positive}, \code{fitted\_logdet}, and \code{Border.sharp}. The determinant argument combines a trace estimate and a shear of the axial and diagonal blocks to obtain \eqref{eq:det}. No additional determinant limit is assumed.

By \eqref{eq:det},
\[
 g_n\ge \delta:=\tfrac12\log2-3/10>0 .
\]
For each $\varepsilon>0$, apply \eqref{eq:gain} with $\eta=\varepsilon/2$ and then take $n$ sufficiently large that $K_0/n<\varepsilon/2$. Proposition~\ref{prop:bridge} yields
\[
 \log(Q_n/n!)\ge n(1-\alpha_*)+\delta-\varepsilon .
\]
Using the one-sided Stirling inequality
$\log(n!)\ge n\log n-n+\tfrac12\log(2\pi n)$ gives
\begin{equation}\label{eq:lowlog}
 \log Q_n\ge n(\log n-\alpha_*)+\tfrac12\log n+
    \tfrac12\log(4\pi)-3/10-\varepsilon .
\end{equation}
Taking $\varepsilon=\delta$ already gives the simpler lower half of \eqref{eq:log}, without any limiting argument in $\varepsilon$.

\section{Adaptive coding with independent clocks}\label{sec:clock}
We prove the upper estimate for each $n\ge1224$ for which $Q_n>0$. Lemma~\ref{lem:low} ensures eventual positivity. Fix the fitted board $q$. Choose a complete placement $U$ uniformly, and independently give each of its $n$ queens a uniform clock in $\{0,\ldots,n-1\}$. This produces exactly $Q_n n^n$ histories. Denote the stage index by $k$, and put $t=k/n$, $u=1-t$, $\ell_v=1-tp_v$. The bounds in \eqref{eq:fit} give $\ell_v\ge c>0$ and $u>0$ even at the last stage.

A queen is past if its clock is strictly less than $k$. A cell is available if no past queen shares any of its four lines. Let $I_v$ indicate whether $U$ occupies diagonal $v$, and $D_v$ whether the diagonal is idle (has no past queen). With $s=s(e)$, $d=d(e)$ write
\[
 B_s=\sum_{e\in s}\frac{q_eD_{d(e)}}{\ell_{d(e)}},
 \qquad T_s=\frac{1}{\ell_s+tB_s},
 \qquad z_e=\frac{q_e T_s}{nu^2\ell_s\ell_d}.
\]
In particular $B_s$ depends on all cells on the sum diagonal, not just available cells. The quantities defining $z_e$ use only past stages. $I_v$ is used in analysis, not by the encoder. Equal clock values are permitted.

\begin{lemma}[History-dependent Kraft bound]\label{lem:kraft}
For the probability experiment just defined,
\begin{equation}\label{eq:kraft}
 \log Q_n+n\log n\le\sum_{k=0}^{n-1}\E\left[
    \sum_{e\text{ available}}z_e-
    \sum_{e\text{ revealed at }k}\log z_e\right].
\end{equation}
\end{lemma}
\begin{proof}
Read a bit for each cell in each stage, in a fixed order. The bit indicates a revelation, and the resulting full history identifies both $U$ and its clocks. In an available position assign mass $e^{-z_e}$ to bit zero and $z_e e^{-z_e}$ to bit one. Their sum is at most one by $1+z\le e^z$. At an unavailable position the bit must be zero, of mass one. At any prefix the current parameters are fixed by the bits in preceding stages, so summing the products over all histories gives at most one. For a history $H$ its mass is $e^{-C(H)}$ with $C(H)$ the cost on the right of \eqref{eq:kraft}. Jensen's inequality for the uniform distribution on the $Q_n n^n$ histories gives the result. Clock ties cause no ambiguity because bits determine the entire stage.
\end{proof}

In the following analysis, condition on a fixed $U$ and average over its independent clocks only. Set $r_v=(1-tI_v)/\ell_v$.
\begin{lemma}[Positive charge and logarithmic charge]\label{lem:mass}
At each stage,
\begin{align}
 n\E\sum_{e\text{ available}}z_e
 &\le\sum_s r_s\E[B_s T_s]+\frac{a}{uc^3},\label{eq:mass}\\
 n\E\sum_{e\text{ revealed at }k}\log z_e
 &\ge\E\sum_{e\in U}\log z_e-\frac{a}{c^2}.\label{eq:logcharge}
\end{align}
\end{lemma}
\begin{proof}
For $e\notin U$, its row and column blockers are distinct queens. If its sum or difference diagonal is occupied, the corresponding blocker is distinct from the row and column blockers and from the other diagonal blocker, since two different lines through $e$ meet only at $e$. Condition the row, column and (if present) sum blockers to have clocks at least $k$. This has probability $u^2(1-tI_s)$. The conditioned clocks can be coupled to be at least as large as their unconditioned values, leaving all other independent clocks unchanged. Increasing clocks can only increase $B_s$ and decrease $T_s$. The idle indicator $D_d$ is unaffected because its blocker is not among those conditioned. Thus
\[
  n\E[\mathbf1_{e\text{ available}}z_e]
       \le r_s\,\frac{q_e}{\ell_d}\E[D_dT_s].
\]
Summing over off-placement cells and extending the nonnegative right side to all cells gives $\sum_s r_s\E[B_sT_s]$. For $e\in U$, availability has probability $u$ (the only blocker is that queen itself). Since $T_s\le1/c$, $q_e\le a/n$ and both $\ell$'s are at least $c$, its extra contribution to $n\E\sum z_e$ is bounded by $a/(nuc^3)$. Summing over the $n$ queens proves \eqref{eq:mass}.

For each $e\in U$ let its clock be $\tau_e$. Conditioning $\tau_e=k$ amounts to resampling that one clock to $k$. For the corresponding $B_s$, this changes at most one summand because the difference diagonal through $e$ intersects $s$ only once. Therefore $\abs{\Delta B_s}\le a/(nc)$ and the mean-value bound for $-\log(\ell_s+tB_s)$ gives $\abs{\Delta\log T_s}\le a/(nc^2)$. The other factors in $z_e$ are fixed. As $\Pr(\tau_e=k)=1/n$, summing the conditional log charges establishes \eqref{eq:logcharge}. The proof does not separate the correlated variables $D_d$ and $T_s$ by a product of means.
\end{proof}

\section{Cancellation and summation}
Define, for each diagonal label,
\[
 F_v(t)=-I_v\log\ell_v+\frac{tp_v(I_v-p_v)}{\ell_v}.
\]
For $p=p_v$, $I=I_v$, $\ell=1-tp$, $r=(1-tI)/\ell$ and $T=1/(\ell+tB)$, the exact identity
\begin{equation}\label{eq:cancel}
 I\log T-(rT-1)B-\frac{tp(I-p)}{\ell}
 = I(\log T-1+1/T)+rt\ell(p-B)^2T
\end{equation}
holds. Both terms on the right are nonnegative, by $\log x\le x-1$ applied to $x=1/T$ and by positivity of the other factors.

Summing \eqref{eq:cancel} over sum diagonals, with $B=B_s$, bounds
$\sum_s r_s B_s T_s$ by
$\sum_s B_s+\sum_{e\in U}\log T_{s(e)}-\sum_{e\in U}\log\ell_{s(e)}-\sum_s F_s(t)$.
The identity $\E D_d=1-tI_d$ gives
\[
 \sum_s\E B_s=\sum_d p_d r_d
  =n-\sum_{e\in U}\log\ell_{d(e)}-\sum_d F_d(t).
\]
Here $\sum_d p_d=n$ and $p_d(1-r_d)=tp_d(I_d-p_d)/\ell_d$. Substitute both estimates into Lemma~\ref{lem:mass}, expanding the logarithm of $z_e$ from Section~\ref{sec:clock}. The stage contribution on the right of \eqref{eq:kraft}, conditioned on $U$, is at most
\begin{equation}\label{eq:stage}
 \frac1n\left[n+\frac{a}{uc^3}-C_U
       +n(\log n+2\log u)+\frac{a}{c^2}-\sum_v F_v(t)\right].
\end{equation}
For a cell in $U$, one queen blocks all four lines. Only one factor of $u$ offsets $u^{-2}$, leaving the harmonic loss $1/(nu)=1/(n-k)$ in \eqref{eq:stage}.

For the quadrature, put $V(t)=tp+(1-tI)\log(1-tp)$. Its derivative is $F(t)$. For $I=0$, $F'(t)=-p^2/(1-tp)^2\le0$. For $I=1$,
\[
 F'(t)=\frac{p}{1-tp}+\frac{p(1-p)}{(1-tp)^2}\ge0.
\]
Thus a left Riemann sum bounds the integral from above for $I=0$, and a right Riemann sum does so for $I=1$. In the second case the two sums differ by $(F(1)-F(0))/n=(p-\log h)/n$. Consequently
\begin{equation}\label{eq:riemann}
 \frac1n\sum_{k=0}^{n-1}F_v(k/n)\ge p_v+(1-I_v)\log h_v
       -\frac{1-\log c}{n}.
\end{equation}
Summing over the two padded families of $2n$ labels each gives total quadrature loss at most $4(1-\log c)$, with $\sum_v p_v=2n$. Also
\[
 \sum_{k=0}^{n-1}\frac{1}{nu}=\sum_{j=1}^n\frac1j\le1+\log n,
 \qquad
 \sum_{k=0}^{n-1}\log u=\sum_{j=1}^n\log(j/n)
 \le-n+1+\log n.
\]
The second inequality follows by comparison of the increasing logarithm with its integral on $[1,n]$ and retaining the last endpoint. For each $U$, summing \eqref{eq:stage} and using \eqref{eq:riemann} bounds the conditional expected cost minus $n\log n$ by the right side below. This expression is independent of $U$ by \eqref{eq:cost}. Averaging over $U$ and applying \eqref{eq:kraft} now gives
\begin{align*}
 \log Q_n\le{}&-3n-C_U-\sum_{v\text{ unused}}\log h_v
  +4(1-\log c)+2+2\log n\\
  &+\frac{a}{c^3}(1+\log n)+\frac{a}{c^2}.
\end{align*}
Substitution of \eqref{eq:cost} and the right side of \eqref{eq:bridge} gives
\[
 \log Q_n\le n(\log n-\alpha_*)+
     4(1-\log c)+2+2\log n+\frac{a}{c^3}(1+\log n)+\frac{a}{c^2}.
\]
Since $\log n\ge1$ in the range considered, the last five terms are at most
\[
   \bigl[4(1-\log c)+4+2a/c^3+a/c^2\bigr]\log n
     = (312+2e^{532}+e^{456})\log n .
\]

Together with \eqref{eq:lowlog}, this also proves
$\log n-\log Q_n/n\to\alpha_*$. Exponentiation gives $Q_n^{1/n}/n\to e^{-\alpha_*}$ along the entire sequence. Uniqueness follows from uniqueness of the real limit and injectivity of $c\mapsto e^{-c}$. In particular $\alpha_*=\alpha$ of Simkin's Theorem 1.1. This proves Theorem~\ref{thm:main}. The Lean proof identifies the rate earlier, using the R3.H1 entropy bound \cite{h1}.

\section{What was known about the correction}\label{sec:related}
\paragraph{The thermodynamic estimate.}
Liu, Liao and Wang \cite{liu} consider $n$ pieces on distinct squares, allowing attacks at positive temperature. Their equation numbers refer here to preprint v2, Section V, pp.~5--6. For $Q_n>0$, in units with Boltzmann constant one, the entropy of the ground states is $S(0)=\log Q_n$ and \mbox{(6)} gives $S(\infty)=\log\binom{n^2}{n}$. Write $I_n=(S(\infty)-S(0))/n$ and identify their $\gamma$ with our $\alpha$. Then exactly
\[
 I_n-(1+\alpha)=
 \left(\frac{1}{n}\log\binom{n^2}{n}-\log n-1\right)-\frac{R_n}{n}.
\]
The parentheses are $O(\log n/n)$ by Stirling, as in their (7)--(8). Thus the last equality of their (10), $I_n=1+\gamma+O(\log n/n)$, is \emph{equivalent} to $R_n=O(\log n)$. In particular, the unsigned bound already appears there.

The step between (8) and (9) approximates $S(0)/n$ by $\log n-\gamma$ without a bound on the error. Equation (9) expresses the entropy difference as a heat-capacity integral. This identity does not supply the missing estimate. Simkin's limit gives only $o(1)$ for the per-queen error. Reading the symbol $\sim$ in the introduction as ratio convergence to one would require $R_n=o(1)$, which is stronger than Simkin's theorem and incompatible with \eqref{eq:log}. We therefore credit (10) as an anticipation of the order. The displayed argument in v2 leaves that order unproved.

For the exact effective rate $\gamma_{\rm eff}(n)=\log n-\log Q_n/n$, \eqref{eq:log} says
\[
 \alpha-\gamma_{\rm eff}(n)=R_n/n=\Theta(\log n/n)>0
 \qquad\text{eventually}.
\]
This gives a benchmark for ground-state entropy. The six-point fit in Fig.~4(b) concerns the Monte Carlo estimate $\gamma_{\rm MC}$ and is described as ad hoc on p.~6. If the exact rate satisfied $\gamma_{\rm eff}(n)-\alpha\sim a n^{-0.81}$ with $a\ne0$, then $|R_n|\sim |a|n^{0.19}$, contrary to \eqref{eq:log}. Our result gives no bounds on simulation or tensor-network errors, local fluctuations or the sizes at which the asymptotic regime starts.

\paragraph{Sharper predictions and other counting formulas.}
Zhang and Ma \cite{zhang} fitted $\log(n!/Q_n)$ by a linear function. Replacing the fitted slope by $\alpha-1$ and assuming a bounded residual would give $R_n=\frac12\log n+O(1)$ by Stirling. Numerical extrapolation in \cite{diy} also suggests a limiting factorial-normalized factor near $2.56$. Neither calculation controls the error for all large orders.

An earlier deletion proposal \cite[Sections 1, 7 and 15]{deletion} targets a relative formula around a discrete optimum. Its separate entropy argument gives error $O(n^{2/3})$ for queens about that finite center. The present proof is independent of the proposed relative formula and its permanent estimate. The dyadic obstruction \cite{doubling} treats the special case of a unit factorial prefactor. Here the comparison starts at \emph{each} sufficiently large order, and the lower gain survives on the full sequence.

There are also proposed relative estimates using a permanent and a quadrature or a rounded row sweep \cite{estimates}, and an exact inclusion--exclusion identity \cite{sieve}. These formulas would require additional growth estimates to control $R_n$ at the logarithmic scale. The public Lean development \cite{snapshot} already contains the result.

\section{Lean certificates and reproducibility}
The proof is in \href{https://github.com/gabrielareto/green97/tree/d7e0a7bc6e2d782b672022ce590ba78da285deda/AB}{\code{gabrielareto/green97}, directory \code{AB}} \cite{snapshot} at commit\par
\noindent\texttt{d7e0a7bc6e2d782b672022ce590ba78da285deda}.
\par The formal target \code{SimkinAB.logarithmic} is \eqref{eq:log}, with an explicit eventual positivity clause and the hypothesis that $c$ satisfies the full-sequence rate. The declaration \code{SimkinAB.bounds} is \eqref{eq:strong}, with $\forall\varepsilon>0\,\exists N_\varepsilon\,\forall n\ge N_\varepsilon$. \code{SimkinAB.polynomial} is Corollary~\ref{cor:power}'s variable-exponent formula. \code{SimkinAB.rate\_unique} proves existence and uniqueness. The threshold $1224$ applies to the fit and the upper bound given positivity.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\linewidth}>{\raggedright\arraybackslash}p{0.68\linewidth}@{}}
\toprule
Paper component & Lean location (within \code{AB/}) \\
\midrule
Ordinary $Q_n$, rate & \code{Challenge.lean}, \code{Solution.lean}: \code{Q}, \code{rate}. \code{Green97.counts} in \code{Entropy.lean}, \code{simkin\_rate} in \code{SimkinBound.lean} \\
Lemma~\ref{lem:fit}, \eqref{eq:cost} & \code{Base.lean}: \code{fittedAllOrders}. \code{Price.lean}: fitted weights, \code{cost}, \code{upper} \\
Lemma~\ref{lem:comp}, Proposition~\ref{prop:bridge} & \code{Profile.lean}: \code{Simkin.comparison}. \code{Lift.lean}: \code{doubled\_trial}. \code{Lower.lean}: \code{Border.doubled}, \code{profile\_bound}. \code{Endpoints.lean}: \code{finite\_bridge} \\
Lemma~\ref{lem:low}, \eqref{eq:lowlog} & \code{Base.lean}: \code{Cloitre.fittedAll}, \code{full\_positive}, \code{fitted\_logdet}. \code{Endpoints.lean}: \code{sharp}, \code{determinant\_lower}, \code{prefactor}. \code{SimkinBound.lean}: \code{log\_lower} \\
Lemma~\ref{lem:kraft} & \code{Adaptive.lean}, \code{Clock.lean}, \code{Front.lean}, \code{Encode.lean}: \code{Timed.encode} \\
Lemma~\ref{lem:mass} & \code{DataT.lean}, \code{WeightT.lean}, \code{MassT.lean}: \code{Timed.log\_lower}, \code{mass} \\
\eqref{eq:cancel}--\eqref{eq:stage} & \code{Dynamic.lean}, \code{Cancel.lean}: \code{Timed.cancel}. \code{CountT.lean}: \code{one\_step} \\
\eqref{eq:riemann}, final sum & \code{SumStage.lean}: \code{K}, \code{sum\_stage}. \code{FinishT.lean}: \code{log\_upper}, \code{bilateral}. \code{CountT.lean}: \code{accounting}, \code{log\_count} \\
Theorem~\ref{thm:main}, Corollary~\ref{cor:power} & \code{CountT.lean}: \code{Timed.improved}. \code{Corollary.lean}: \code{Timed.two\_sided}, \code{Timed.main}. \code{Solution.lean}: \code{k\_eq} and all three count statements \\
\bottomrule
\end{tabular}
\end{center}

\newpage
\paragraph{Reproducing the certificate.}
Use a clean Linux environment with elan and the comparator sandbox dependencies listed in the repository workflow. Run
\begin{verbatim}
git clone https://github.com/gabrielareto/green97.git
cd green97
git checkout --detach d7e0a7bc6e2d782b672022ce590ba78da285deda
cd AB
lake exe cache get
lake build
lake comparator --config comparator.json
\end{verbatim}
Use the committed manifest (Lean 4.37.1, Mathlib \code{58f6e1abecd1}). The hosted run \cite{run} reports agreement on all five targets. Four are relevant here. The other, \code{approximation}, concerns the finite variational minimum and does not check the digits in \cite{alpha}. The five specification holes in \code{Challenge.lean} are intentional. The implementation in \code{Solution.lean} does not import it. Check the transitive axiom list against \code{propext}, \code{Classical.choice} and \code{Quot.sound}. The report records acceptance by Lean, con-ron and nanoda. The two additional kernels check the same exported proof data.

The signed report in \cite{run} covers the public port. An earlier build used Lean 4.33.1 with a same-distribution \code{leanchecker} replay. The editorial audit reused the public build, checked its source and report digests and read the target statements independently of the proof. The Lean checks apply to the declarations and their dependencies. The factorial bound before passage to the lower limit is also proved directly in \code{Border.bound\_for\_any\_rate}. The passage to the lower limit, the literature comparison and the exposition have no separate formal certificate.

\section{Open questions and reuse of the proof}
\begin{enumerate}
\item Does $R_n/\log n$ converge to $1/2$? The lower bound is already available. On the upper side, \code{Timed.one\_step} and \code{sum\_stage} separate the losses in charging occupied cells from those in the final logarithmic sum. A sharper estimate would need to control their combined coefficient.
\item Is $R_n-\frac12\log n$ bounded, and does it converge? Equivalently, is $Q_n/(n!e^{(1-\alpha)n})$ bounded above, and does it have a positive finite limit? The bridge \code{finite\_bridge} costs only $O(1/n)$ in the logarithm. A possible next step is a matching upper estimate for \eqref{eq:gain} that retains the determinant and squared masses. One would still have to control the limit of their combination.
\item Can the threshold be made effective? The upper argument starts at $1224$ given positivity. One can isolate the eventual quantifiers in \code{Cloitre.fittedAll} and track their dependence on the loss parameter before changing the clock argument.
\end{enumerate}

\newpage
\section*{Contributions, AI use and verification}
\paragraph{Human contribution.}
Gabriel Arellano directed the investigation. In early work he formulated sampling with replacement, treating coincident queens as a failure, and asked how much area remained available conditional on a legal pair. He implemented the four collision tests $i,j,i+j,i-j$ in R and investigated overlapping attacks and dependence among pair conflicts. Those questions motivated examining how local errors accumulate over the full board. The law of a prefix of a uniform complete placement used here differs from the law of a uniform legal partial placement.

Arellano selected the error in the ordinary full-board count as a separate objective from computing the rate. He required a result across all large orders, a comparison of the two lower bounds with the formal statements, and a review of the thermodynamic precedent. He specified the parallel presentation with Simkin's theorem and limited the main claim to the formally checked bounds.

\paragraph{AI contribution.}
OpenAI systems (ChatGPT and Codex, including GPT-6 for the final review) developed the mathematical argument and wrote the proofs and manuscript. The earlier AI-assisted work under Arellano's direction developed the fitted weights, deletion estimates, determinant control and comparison under doubling. For this result the systems combined the fixed-profile comparison with iteration from arbitrary starting orders, retained the determinant gain, and adapted the sequential entropy code to independent finite clocks. They derived the history-dependent prices, the conditional comparison of blockers, the one-clock perturbation bound and the cancellation in \eqref{eq:cancel}.

The systems implemented and ported the Lean modules, prepared the comparison targets and checked the reported dependencies. Separate AI readings reconstructed the quantifiers and counting conventions from the statements. Additional checks enumerated small boards, tested clock inequalities with rational arithmetic and checked cancellation symbolically. AI systems searched and compared the literature, including the normalization of (10) in \cite{liu}. Complete model-version records are unavailable. This text is primarily AI-generated. No part of this contribution is reported as checked and understood by a human.

\paragraph{Prior sources and rights.}
The Left to Solve reduction R3 and the R3.H1 entropy code are credited to \code{@bigdegenenergy} \cite{h1}. R3.H2 and the A000170 contribution are credited to \code{@gabrielareto} \cite{h2,cloitre}. The absolute-distance convention is credited to \code{@Dugongue} with Claude Code, and the injectivity convention to the Formal Conjectures Authors. Benoit Cloitre posed the conjecture behind A000170. The file \href{https://github.com/gabrielareto/green97/blob/d7e0a7bc6e2d782b672022ce590ba78da285deda/AB/SOURCES.md}{\code{AB/SOURCES.md}} identifies upstream revisions, line ranges and adaptations. The separately linked code retains its Apache-2.0 license and notices. This article is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\clearpage
\begin{thebibliography}{99}
\small
\bibitem{simkin} M. Simkin, \emph{The number of $n$-queens configurations}, Advances in Mathematics 427 (2023), 109127. \href{https://doi.org/10.1016/j.aim.2023.109127}{doi:10.1016/j.aim.2023.109127}. \href{https://arxiv.org/pdf/2107.13460v3}{arXiv:2107.13460v3}, Theorems 1.1 and 2.24.
\bibitem{green} B. Green, \emph{100 open problems}, problem 97, pp. 45--46. \href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{Author's problem list}.
\bibitem{alpha} G. Arellano, \emph{Computing the n-queens constant to a prescribed tolerance}, \href{https://hexagonmath.org/2701.01770v1}{Hexagon 2701.01770v1} (2027), pp.~1--2, Section 11 and \href{https://hexagonmath.org/src/2701.01770v1}{\code{anc/alpha.json}}. \href{https://github.com/gabrielareto/queens-lab/blob/0352d72aa449e4e71f24ccff1dcc079f979cb23e/results/simkin-alpha/evidence/128.bounds}{Interval endpoints}.
\bibitem{nobel} P. Nobel, A. Agrawal and S. Boyd, \emph{Computing tighter bounds on the n-queens constant via Newton's method}, Optimization Letters 17 (2023), 1229--1240. \href{https://doi.org/10.1007/s11590-022-01933-2}{doi:10.1007/s11590-022-01933-2}.
\bibitem{liu} Z.-Y. Liu, H.-J. Liao and L. Wang, \emph{Statistical mechanics of the N-queens problem}, \href{https://doi.org/10.1103/cx7m-n3d5}{Physical Review E 114 (2026), 034125}. Equation and figure references here are to \href{https://arxiv.org/pdf/2605.10326v2}{arXiv:2605.10326v2}, pp.~1, 5--6. The \href{https://pubmed.ncbi.nlm.nih.gov/42888706/}{journal abstract} was checked. The full journal text was unavailable for comparison.
\bibitem{zhang} C. Zhang and J. Ma, \emph{Counting solutions for the $N$-queens and Latin-square problems by Monte Carlo simulations}, \href{https://doi.org/10.1103/PhysRevE.79.016703}{Physical Review E 79 (2009), 016703}. \href{https://pmc.ncbi.nlm.nih.gov/articles/PMC2682695/}{Author manuscript}, paragraph preceding Table I.
\bibitem{diy} Piece of DIY, \emph{7. n-queens solution structure}, \href{https://pieceofdiy.com/queens/7-solution-structure/}{online numerical study}, questions 29--31 and 69 (accessed 2 January 2027).
\bibitem{deletion} G. Arellano, \emph{A deletion argument for counting permutations with extra exclusions}, \href{https://hexagonmath.org/2612.11312v1}{Hexagon 2612.11312v1} (2026).
\bibitem{doubling} G. Arellano, \emph{A dyadic obstruction to Cloitre's strong queens conjecture}, \href{https://hexagonmath.org/2612.11386v2}{Hexagon 2612.11386v2} (2027).
\bibitem{estimates} Left to Solve submissions for Green 97 (2026). \code{@RiverMint78}, \href{https://github.com/RiverMint78/open-math-agents/blob/506726439af4994097f97742e562c1927fdc97e4/proofs/Green97.green_97.lean}{\code{explicit\_asymptotic}}, lines 26232--26246. \code{@asieke}, \href{https://github.com/asieke/open-math-agents/blob/8b1b3b885b5b6defd86c8a54d34b126ccf53c1b9/proofs/Green97.green_97.lean}{\code{Sweep.ratio}}, lines 630--660.
\bibitem{sieve} \code{@kent234535} with Codex, Green 97, Left to Solve (2026), \href{https://github.com/lefttosolve2/open-math-agents/blob/3af074aafab93a6c6467ef40e0f9c4712cc8cd44/proofs/Green97.green_97.lean}{\code{LineSieve.exact\_formula}}.
\bibitem{h1} \code{@bigdegenenergy}, Green97 \href{https://github.com/lefttosolve2/open-math-agents/blob/6aed36b010afe9c13f908f95a46260a37350fc21/reductions/Green97.green_97.variants.simkin.R3.lean}{R3} and R3.H1, Left to Solve, commit 6aed36b, \href{https://github.com/lefttosolve2/open-math-agents/blob/6aed36b010afe9c13f908f95a46260a37350fc21/proofs/Green97.green_97.variants.simkin.R3.H1.lean}{R3.H1 proof}.
\bibitem{h2} \code{@gabrielareto}, Green97 R3.H2, Left to Solve, commit 6aed36b, \href{https://github.com/lefttosolve2/open-math-agents/blob/6aed36b010afe9c13f908f95a46260a37350fc21/proofs/Green97.green_97.variants.simkin.R3.H2.lean}{R3.H2 proof}.
\bibitem{cloitre} \code{@gabrielareto} and contributors, A000170, Left to Solve, commit 65b75da, \href{https://github.com/lefttosolve2/open-math-agents/blob/65b75daeed14ce2424f0cb5ac9b087a19aa6dd02/proofs/oeis-a000170.lean}{formal proof}.
\bibitem{snapshot} G. Arellano, \emph{A logarithmic remainder and a finite approximation for ordinary $n$-queens}, \href{https://github.com/gabrielareto/green97/tree/d7e0a7bc6e2d782b672022ce590ba78da285deda}{green97 snapshot d7e0a7b}, Apache-2.0.
\bibitem{run} GitHub Actions, \href{https://github.com/gabrielareto/green97/actions/runs/53274695971}{run 53274695971}, verification and signed evidence. \href{https://github.com/gabrielareto/green97/attestations/90049087}{attestation 90049087}.
\end{thebibliography}
\end{document}